\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{{}^{\top}}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\sgn}{sgn}

\title{Must Latent Variables Be Gaussian\\for Alignment to Recover Them Linearly?}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Self-supervised training by alignment looks for an encoder that changes little between two related views, under a constraint that prevents collapse. For worlds with stationary transitions and additive noise it is known that this recovers Gaussian latent variables up to a rotation if they follow linear dynamics with one common positive correlation. We study the converse: if optimal whitened encoders exist and are all linear, must the latent variables be Gaussian? The answer depends on the dynamics. It is yes for linear dynamics with an invertible matrix and nonsingular noise covariance, for latent variables with finite variance, dependent or not. It is yes for the small-step form of the loss and diffusions with constant nonsingular noise and locally bounded drift, reversible or not, dependent or not. It can be no for nonlinear dynamics in discrete time. For a broad class of noise densities and weak coupling we construct a world with a positive non-Gaussian density, also with independent coordinates, in which the optimal whitened encoders are exactly the linear ones, and we give an example on four points in closed form. In these worlds whitening recovers the latent variables up to an invertible linear map, while a constraint that makes the embedding Gaussian excludes such a recovery. The main tool is a criterion: the linear encoders are exactly the optimal ones if and only if the sum of the forward prediction and the backward regression is linear and a spectral gap holds.
\end{abstract}

\section{Introduction}

Joint-embedding methods train an encoder such that two related views, for example two nearby frames of a video, get nearby embeddings, under a constraint that prevents a constant encoder. In \cite{world} it is asked when such an encoder recovers the latent variables of the world. The setting there is a pair $(z,z')$ of latent states with equal marginals and additive noise, $z'=m(z)+\eta$. For $z\sim N(0,I)$ and $z'=\rho z+\sqrt{1-\rho^2}\,\eta$ with Gaussian $\eta$ and one common $\rho\in(0,1)$, the optimal encoders with identity covariance are exactly the orthogonal maps. The converse \cite[Theorem 2]{world} says that only Gaussian latent variables have this property: if every optimal encoder with identity covariance is linear, $z$ is Gaussian. It is stated for independent coordinates.

We study this converse with and without independence. Throughout, its assumption is read as: optimal encoders exist and are all linear.

\paragraph{Results.}
\begin{itemize}
\item \emph{Linear dynamics: yes.} If $z'=Mz+\eta$ with $M$ invertible and $\Cov\eta$ nonsingular, and one linear encoder is optimal, $z$ and $\eta$ are Gaussian (Theorem \ref{thm:linear}). The coordinates of $z$ may be dependent, and finite variance is enough.
\item \emph{Diffusions with constant nonsingular noise, for the small-step form of the loss: yes}, for every locally bounded drift, reversible or not, and for dependent coordinates (Theorem \ref{thm:diffusion}).
\item \emph{Nonlinear dynamics in discrete time: not always.} For many noise densities there is a world with a positive non-Gaussian density in which the optimal whitened encoders are exactly the linear ones (Theorem \ref{thm:world}). Proposition \ref{prop:four} gives an example on four points in closed form.
\end{itemize}

Independent copies of the one-dimensional worlds of Theorem \ref{thm:world} satisfy the three assumptions stated in \cite{world}: independence, stationarity and additive noise. This suggests a possible gap in \cite[Theorem 2]{world} when it is read for discrete time steps. The additive noise is motivated there by short time steps of a diffusion with constant noise, and the proof uses the generator of that diffusion. It is also noted there that such a diffusion forces the linear dynamics of the Gaussian world, and that certain maps in discrete time are not produced by any such diffusion over a short interval. So the intended case is that of short steps. For it Theorem \ref{thm:diffusion} confirms the conclusion without independence, for the Dirichlet form that replaces the loss in the limit. Linear dynamics or reversibility close the gap as well if $z$ has full support (Remark \ref{rem:close}).

\paragraph{What this means for the choice of the constraint.} In the worlds of Theorem \ref{thm:world} whitening recovers the latent variables up to an invertible linear map. A constraint that makes the embedding Gaussian rules out such a recovery, because no invertible linear image of a non-Gaussian $z$ is Gaussian.

\paragraph{Previous work.} For reversible diffusions with full support and natural boundary conditions, the equivalence between affine recovery and Gaussian latent variables is shown in \cite[Theorem 2]{blind} for each coordinate. For reversible diffusions on manifolds a converse is \cite[Theorem 4.2]{beyond}. Its constraint is that the encoder preserves the law of $z$, and it assumes an isotropic covariance, a discrete spectrum and that a spectral lower bound of the loss is attained. On $\R^N$ it gives a Gaussian law without independence. Theorem \ref{thm:diffusion} uses whitening, allows drifts that are not reversible, and needs no assumption on the spectrum. In \cite{blind} it is pointed out that the converse is a statement about reversible diffusions with full support, with laws on bounded domains or on finitely many points as exceptions. The equivalence is not claimed there for general reversible kernels with additive noise, and non-reversible ones are left open. Section \ref{sec:remarks} says what follows for both from our results. An appendix of \cite{world} notes that a Gaussian marginal does not force linear dynamics in discrete time. That concerns Gaussian $z$, whereas the worlds here have non-Gaussian $z$. For one coordinate, Theorem \ref{thm:linear} is close to the known fact that causal linear autoregressive processes are reversible in time only for Gaussian noise \cite[Theorem 1]{peters}. Here only the regression of $z$ on $z'$ is assumed to be linear.

\section{Setting and criterion}

Let $(z,z')$ have equal marginals on $\R^N$ with finite variance, and $z'=m(z)+\eta$ with $\eta$ independent of $z$ and $\E\eta=0$. The mean of $z$ is 0 and its covariance is nonsingular. An encoder $h:\R^N\to\R^N$ is \emph{whitened} if $\E h(z)=0$ and $\Cov h(z)=I$. The loss is $\E|h(z')-h(z)|^2$. An encoder is \emph{linear} if $h(z)=Pz$ with a matrix $P$.

Write $L^2_0$ for the space of square-integrable functions of $z$ with mean 0, and
\[
Tf(z)=\E[f(z')\mid z],\qquad T^*f(y)=\E[f(z)\mid z'=y],\qquad S=\tfrac12(T+T^*).
\]
$S$ is a self-adjoint contraction on $L^2_0$. Let $V\subset L^2_0$ be the space of the functions $z\mapsto v\cdot z$ and $V^\perp$ its orthogonal complement in $L^2_0$. For whitened $h$ the loss is $2N-2\sum_i\langle h_i,Sh_i\rangle$.

\begin{lemma}[Criterion]\label{lem:crit}
The optimal whitened encoders exist and are all linear if and only if
\begin{enumerate}
\item[(i)] $m(z)+\E[z\mid z'=z]=2Bz$ almost surely for some matrix $B$, where the second term is the function $y\mapsto\E[z\mid z'=y]$ at $y=z$. In other words, $S$ maps $V$ into $V$.
\item[(ii)] The smallest eigenvalue $\beta$ of $S$ on $V$ satisfies $\beta>\langle f,Sf\rangle/|f|^2$ for every $f\in V^\perp$ with $f\ne0$.
\end{enumerate}
If one linear encoder is optimal among the whitened encoders, then (i) holds, and all whitened linear encoders are optimal.
\end{lemma}

So the forward prediction $\E[z'\mid z]$ and the backward regression $\E[z\mid z']$ need to have a linear \emph{mean}. Each of them may be nonlinear. This is the reason why the converse can fail.

\begin{proof}
The components of a whitened linear $h$ form an orthonormal basis of $V$, and the loss depends only on their span. So one whitened linear encoder is optimal if and only if all are. Let them be optimal. Let $v\in V$ and $f\in V^\perp$ be unit vectors, extend $v$ to an orthonormal basis of $V$, and replace $v$ by $\cos(t)v+\sin(t)f$. The encoder stays whitened, so the derivative $2\langle Sv,f\rangle$ of $\langle v,Sv\rangle$ at $t=0$ must vanish. Hence $SV\subset V$. This is (i), since $T$ maps $z$ to $m(z)$, as $\E\eta=0$, and $T^*$ maps it to $\E[z\mid z'=\cdot\,]$. If a unit vector $f\in V^\perp$ violates (ii), we exchange the eigenvector of $\beta$ for $f$ and get an encoder that is optimal and not linear.

Conversely let (i) and (ii) hold. Let $h$ be whitened, $h_i=v_i+f_i$ with $v_i\in V$ and $f_i\in V^\perp$, $F=\sum_i|f_i|^2$ and $Q=\sum_iv_i\langle v_i,\cdot\,\rangle$ on $V$. Then $0\le Q\le I$, since $Qv=\sum_i\mathrm{pr}_V(h_i)\langle h_i,v\rangle$ with orthonormal $h_i$, and $\tr Q=N-F$. By (i) the cross terms vanish, so
\[
\sum_i\langle h_i,Sh_i\rangle=\tr(SQ)+\sum_i\langle f_i,Sf_i\rangle\le\tr S|_V-\beta F+\sum_i\langle f_i,Sf_i\rangle .
\]
Here we used $\tr(S(I-Q))\ge\beta\tr(I-Q)=\beta F$ on $V$. The right side is smaller than $\tr S|_V$ unless $F=0$, and for $F=0$ the encoder is linear and has the value $\tr S|_V$.
\end{proof}

\section{Discrete time: worlds that are not Gaussian}

\begin{theorem}[Non-Gaussian worlds]\label{thm:world}
Let $q$ be a positive probability density on $\R^N$ with mean 0, covariance $I$ and $\E_qe^{\kappa|x|}<\infty$ for some $\kappa>0$, whose score $s=\nabla\log q$ is bounded and Lipschitz. If $N\ge2$, let $q$ be radial. For all small $\rho>0$ there is a map
\[
m(y)=\rho\,(2y+s(y))+O(\rho^2)
\]
such that $z'=m(z)+\eta$ with $\eta\sim q$ has a stationary law with a positive density $p$, and
\begin{itemize}
\item the optimal whitened encoders are exactly the whitened linear maps,
\item $z$ is not Gaussian.
\end{itemize}
The same holds for any number of independent copies of a one-dimensional world of this kind.
\end{theorem}

Examples are $q(x)=\frac12\operatorname{sech}(\pi x/2)$ on $\R$, and $q(x)$ proportional to $\exp(-c\sqrt{1+|x|^2})$ on $\R^N$ with $c>0$ chosen such that the covariance is $I$. In the second example with $N\ge2$, $z$ is radial and not Gaussian, so its coordinates are dependent in every basis. The proof does not quantify how small $\rho$ must be. Section \ref{sec:num} has numerical values.

\begin{proof}
Let $|s|\le C$, and let $s$ have the Lipschitz constant $C_2$. All bounds $O(\cdot)$ below depend on $q$ and $N$ only.

\emph{(a) The kernel.} Write $m=\rho w$, with $w$ in a fixed ball of the space $\mathcal X$ of measurable maps with finite norm $\sup_y|w(y)|/(1+|y|)$. For $N\ge2$ we also ask that $w$ commutes with rotations and reflections. All steps below preserve this. Put $k(x,y)=q(y-\rho w(x))/q(y)$. Since $|\log q(y-h)-\log q(y)|\le C|h|$, the derivative of $h\mapsto q(y-h)/q(y)+h\cdot s(y)$ is at most
\[
|s(y)-s(y-h)|+|s(y-h)|\Bigl|1-\frac{q(y-h)}{q(y)}\Bigr|\le(C_2+C^2)\,|h|\,e^{C|h|}
\]
in norm. Hence
\begin{align}
|k(x,y)-1|&\le C\rho|w(x)|\,e^{C\rho|w(x)|},\notag\\
|k(x,y)-1+\rho\,w(x)\cdot s(y)|&\le(C_2+C^2)\,\rho^2|w(x)|^2e^{C\rho|w(x)|}.\label{eq:k}
\end{align}
For two maps $w,\tilde w$ the difference of the functions $k+\rho w\cdot s$ is at most $(C_2+C^2)\rho^2|w-\tilde w|\max(|w|,|\tilde w|)e^{C\rho\max(|w|,|\tilde w|)}$ at $x$. As $|w(x)|\le\mathrm{const}\cdot(1+|x|)$, for small $\rho$ all these bounds are integrable in $x$ against $q$, also after multiplication with a power of $|x|$.

\emph{(b) The stationary law.} A density $p=qu$ is stationary if $u(y)=\int q(x)u(x)k(x,y)\dd x$. So $p=qu$ is stationary with mass 1 if
\[
u(y)=1+\int q(x)u(x)\bigl(k(x,y)-1\bigr)\dd x,
\]
because $\int q(y)(k(x,y)-1)\dd y=0$ shows that a bounded solution has $\int qu=1$. The linear part on the right has the norm $O(\rho)$ on bounded functions. So there is exactly one bounded solution, $u=1+O(\rho)$ uniformly, it is positive for small $\rho$, and it depends on $w$ with a Lipschitz constant $O(\rho)$. In particular $p$ is a positive density, $z$ has finite variance, and $\Cov z$ is nonsingular.

\emph{(c) The backward regression.} Let $r(y)=\E[z\mid z'=y]$ and $a=\E z$. Since $\int(x-a)q(x)u(x)\dd x=0$,
\[
r(y)-a=\frac1{u(y)}\int(x-a)\,q(x)u(x)\,(k(x,y)-1)\dd x=-\rho\,c_w\,s(y)+\rho^2R_w(y).
\]
Here we used \eqref{eq:k}, $u=1+O(\rho)$ and $a=\E_q[xu]=O(\rho)$, and $\E_q[x\,w(x)\T]=c_wI$. For $N\ge2$ this matrix is a multiple of $I$ because it commutes with all rotations and reflections. The remainder $R_w$ is bounded in $y$, uniformly in $w$, and Lipschitz in $w$ with respect to the supremum norm, because $a$, $u$ and the bounds in (a) are Lipschitz in $w$ with constants $O(\rho)$ and, for \eqref{eq:k}, $O(\rho^2)$.

\emph{(d) The fixed point.} We want $m+r-a=2\rho y$, that is
\[
w-c_ws=2y-\rho R_w .
\]
Integration by parts gives $\E_q[x\,s(x)\T]=-I$, so $c_s=-1$. Hence $w-c_ws=f$ has the solution $w=f+\frac{c_f}2s$, which is a bounded linear function of $f\in\mathcal X$: applying $c$ to both sides gives $2c_w=c_f$. So for small $\rho$ the equation is a fixed point equation for a contraction. Its solution is $w=2y+s+O(\rho)$, since $c_f=2$ for $f=2y$. By construction $m(y)+r(y)-a=2\rho y$. We take the mean with respect to $p$. Since $\E\eta=0$, we have $\E m(z)=\E z'=a$, and $\E r=a$. So $a=2\rho a$ and $a=0$. This is condition (i) of Lemma \ref{lem:crit} with $B=\rho I$.

\emph{(e) The gap.} With respect to $p$, the operator $T$ has the kernel $k(x,y)/u(y)$. Since $w=2x+s(x)+O(\rho)$ and $\E_q[2x+s]=0$, the equation for $u$ gives $u=1+O(\rho^2)$. So the kernel is $1-\rho(2x+s(x))\cdot s(y)$ up to an error with Hilbert--Schmidt norm $O(\rho^2)$. Put $\tau(x)=x+s(x)$. Then
\[
-(2x+s(x))\cdot s(y)=(x+\tau(x))\cdot(y-\tau(y))=x\cdot y-\tau(x)\cdot\tau(y)+\bigl[\tau(x)\cdot y-x\cdot\tau(y)\bigr],
\]
and the bracket is antisymmetric in $x$ and $y$. On $L^2_0(p)$ the constant kernel 1 acts as 0. So
\[
\langle f,Sf\rangle=\rho\Bigl(\sum_i\langle y_i,f\rangle^2-\sum_i\langle\tau_i,f\rangle^2\Bigr)+O(\rho^2)|f|^2 .
\]
For $f\in V^\perp$ the first sum is 0, so $\langle f,Sf\rangle\le C'\rho^2|f|^2$. On $V$ we have $S=\rho$ exactly, by (d). So condition (ii) holds for small $\rho$, and Lemma \ref{lem:crit} applies.

\emph{(f) $z$ is not Gaussian.} For small $\rho$ we have $p\ge q/2$, and $q(y)\ge q(0)e^{-C|y|}$. This decays more slowly than every Gaussian density.

\emph{Independent copies.} For a set $J$ of copies consider the functions that depend on exactly these coordinates and have mean 0 in each of them. These spaces are orthogonal, they span $L^2_0$, and $T$, $T^*$ and $S$ preserve them. For $|J|=1$ step (e) applies. For $|J|\ge2$ the operator $T$ is a tensor product there, so its norm is at most $|T_1|^2$, where $|T_1|=O(\rho)$ is the norm of $T$ on $L^2_0(p)$ for one copy. Hence $\langle f,Sf\rangle\le O(\rho^2)|f|^2$. So (i) and (ii) hold with $\beta=\rho$. A vector with independent coordinates that are not Gaussian is not Gaussian.
\end{proof}

\begin{proposition}[Closed form]\label{prop:four}
Let $\pi=(\sqrt{73}-3)/16$, let $\eta$ be $-2,0,2$ with the probabilities $\pi,1-2\pi,\pi$, and $m(z)=\sgn z$. The stationary law on $\{-3,-1,1,3\}$ has the weights $\frac\pi2,\frac{1-\pi}2,\frac{1-\pi}2,\frac\pi2$. The optimal whitened encoders are exactly the whitened linear ones, for one copy and for any number of independent copies.
\end{proposition}
\begin{proof}
The law is stationary: both signs have probability $\frac12$, and $z'=3$ has the probability $\frac\pi2$. The function $Tf$ depends on the sign of $z$ only. So $Tf=\langle\delta,f\rangle e$ on $L^2_0$ with $e=\sgn$ and
\[
\delta(y)=\E[e(z)\mid z'=y]=(-1,-d,d,1)\ \text{ at }\ y=-3,-1,1,3,\qquad d=\frac{1-3\pi}{1-\pi}.
\]
Let $D=|\delta|$. Then $S=\frac12(e\langle\delta,\cdot\,\rangle+\delta\langle e,\cdot\,\rangle)$ has the eigenvectors $e\pm\delta/D$ with the eigenvalues $\frac12(\langle e,\delta\rangle\pm D)$, and is 0 on their complement. The vector $e+\delta/D$ is proportional to $z$ if and only if $1+\frac1D=3\bigl(1+\frac dD\bigr)$, that is $d=\frac{1-2D}3$. Together with $D^2=\pi+(1-\pi)d^2$ this gives $8\pi^2+3\pi-2=0$, which holds for the given $\pi$, and then $D=\frac{4\pi-1}{1-\pi}$. The eigenvalue on $V$ is $\lambda=\frac{13+\sqrt{73}}{48}\approx0.449$, and the other ones are 0 and about $-0.142$. So Lemma \ref{lem:crit} applies. For independent copies we argue as for Theorem \ref{thm:world}: for $|J|\ge2$ the norm of $T$ is at most $D^2\approx0.349<\lambda$.
\end{proof}

\section{Linear dynamics}

\begin{theorem}\label{thm:linear}
Let $z'=Mz+\eta$, where $M$ is invertible and $\Cov\eta$ is nonsingular. If one linear encoder is optimal among the whitened encoders, then $z$ and $\eta$ are Gaussian.
\end{theorem}
\begin{proof}
After a linear change of coordinates $\Cov z=I$. Then $MM\T=I-\Cov\eta$, so $|M|<1$. By Lemma \ref{lem:crit} (i) and since $m$ is linear, $\E[z\mid z']$ is linear in $z'$. It equals $Az'$ with $A=\E[zz'\T]=M\T$. Let $\varphi$ and $\nu$ be the characteristic functions of $z$ and $\eta$. From $z'=Mz+\eta$, and from $\E[z\,e^{it\cdot z'}]=\E[Az'e^{it\cdot z'}]$, we get for all $t$
\begin{align}
\varphi(t)&=\varphi(At)\,\nu(t),\label{eq:one}\\
\nabla\varphi(At)\,\nu(t)&=A\,\nabla\varphi(t).\label{eq:two}
\end{align}
The function $\varphi$ is twice continuously differentiable. Choose $r_0>0$ with $\varphi\ne0$ on $U=\{|t|<r_0\}$. Then $A$ maps $U$ into $U$, and $\nu\ne0$ on $U$ by \eqref{eq:one}. On $U$ let $g=\log\varphi+\frac12|t|^2$. Then $g$, its gradient and its second derivative $H$ vanish at 0. Dividing \eqref{eq:two} by \eqref{eq:one} gives $\nabla g(At)=A\nabla g(t)$, and by differentiation $H(At)A=AH(t)$.

This holds for the real and the imaginary part of $H$ separately. So let $H$ be one of them, a real symmetric matrix for every $t$. Then $H(A^nt)=A^nH(t)A^{-n}$ has the same characteristic polynomial as $H(t)$, and it tends to $H(0)=0$. So all eigenvalues of $H(t)$ are 0, and $H(t)=0$, since it is symmetric. Hence $g=0$ and $\nabla\varphi(t)=-t\varphi(t)$ on $U$.

If this equation holds at $At$, then by \eqref{eq:two} and \eqref{eq:one} $A\nabla\varphi(t)=-At\,\varphi(At)\nu(t)=-At\,\varphi(t)$. So it holds at $t$, as $A$ is invertible, also where $\varphi$ might vanish. For every $t$ some $A^nt$ lies in $U$, so it holds everywhere. Thus $\varphi(t)=e^{-|t|^2/2}$, and by \eqref{eq:one} $\nu(t)=e^{-(|t|^2-|At|^2)/2}$.
\end{proof}

The invertibility of $M$ is needed: for $M=0$ every whitened encoder is optimal.

\begin{corollary}[Reversible pairs]\label{cor:rev}
If $(z,z')$ and $(z',z)$ have the same law and one linear encoder is optimal among the whitened ones, then $m$ is linear. So if also $m$ is invertible and $\Cov\eta$ is nonsingular, $z$ is Gaussian.
\end{corollary}
\begin{proof}
Here $T=T^*$, so (i) in Lemma \ref{lem:crit} reads $m(z)=Bz$. Apply Theorem \ref{thm:linear}.
\end{proof}

\section{Diffusions in the limit of small time steps}

\begin{theorem}\label{thm:diffusion}
Let $z$ have mean 0, finite variance and nonsingular covariance, and let its law $\mu$ be a stationary law of $\mathrm dz=b(z)\dd t+\sigma\dd W$ with $b$ locally bounded and measurable and $K=\frac12\sigma\sigma\T$ constant and nonsingular. Consider the small-step form of the loss,
\[
\mathcal E(h)=\sum_i\int\nabla h_i\cdot K\nabla h_i\dd\mu ,
\]
on encoders whose components lie in the sum of $V$, $C_c^\infty(\R^N)$ and the constants. If a linear encoder minimizes $\mathcal E$ among the whitened ones of this class, $\mu$ is Gaussian.
\end{theorem}
\begin{proof}
For $f\in C_c^\infty$ let $\tilde f$ be $f$ minus its projection in $L^2(\mu)$ on $V$ and the constants. If $\tilde f\ne0$ in $L^2(\mu)$, the first variation as in Lemma \ref{lem:crit} gives
\begin{equation}\label{eq:first}
\int\nabla(v\cdot z)\cdot K\nabla\tilde f\dd\mu=0\qquad\text{for all }v.
\end{equation}
The left side is linear in $f$, and the $f$ with $\tilde f=0$ $\mu$-almost everywhere form a subspace.

\emph{This subspace is proper.} Otherwise all functions in $C_c^\infty$ would be affine $\mu$-almost everywhere. Then $\mu$ would consist of finitely many atoms $x_0,\dots,x_k$. Take $f\in C_c^\infty$ with $f(x)=|x-x_0|^2$ near $x_0$ and $f=0$ near the other atoms. Stationarity gives
\[
0=\int\Bigl(b\cdot\nabla f+\sum_{i,j}K_{ij}\,\partial_i\partial_jf\Bigr)\dd\mu=2\tr(K)\,\mu(\{x_0\})>0,
\]
a contradiction.

A linear functional that vanishes outside a proper subspace vanishes everywhere. So \eqref{eq:first} holds for all $f\in C_c^\infty$. The projection of $f$ on $V$ is $z\cdot\Lambda\int yf(y)\dd\mu(y)$ with $\Lambda=\Cov(z)^{-1}$, hence
\[
\int\nabla f\dd\mu=\Lambda\int zf\dd\mu .
\]
In the sense of distributions this is $\nabla\mu=-\Lambda z\mu$. Therefore $\nabla(e^{z\cdot\Lambda z/2}\mu)=0$, and $\mu$ is Gaussian.
\end{proof}

The drift enters only in the exclusion of laws on finitely many points. So neither reversibility nor independence plays a role.

\section{Remarks}\label{sec:remarks}

\begin{remark}\label{rem:close}
\emph{Linear dynamics and reversibility under the assumptions of \cite{world}.} Let the coordinates be independent with $z_i'=m_i(z_i)+\eta_i$, let $z$ have full support, and let optimal whitened encoders exist and be all linear. If $m$ is linear, $z$ is Gaussian. Here $z_i'=\rho_iz_i+\eta_i$. If $\rho_i=0$, then $S$ vanishes on the functions of $z_i$, so $\beta\le0$, and (ii) fails for nonlinear functions of $z_i$. If $\eta_i=0$, stationarity of the variance gives $\rho_i=\pm1$. For $\rho_i=1$, $S$ is the identity on the functions of $z_i$, which contradicts (ii). For $\rho_i=-1$ we have $\beta=-1$, the smallest possible value, which contradicts (ii) as well. So Theorem \ref{thm:linear} applies. If the pair is reversible, $m$ is linear by Corollary \ref{cor:rev}.

So for full support and independent coordinates, as in \cite{blind}, the converse extends to reversible kernels with additive noise. The other direction does not: for a Gaussian $z$ and $z'=-\frac12z+\sqrt{3/4}\,\eta$ with Gaussian $\eta$, the function $z^2-1$ has the eigenvalue $\frac14$ and $z$ has $-\frac12$. For kernels that are not reversible the converse can fail by Theorem \ref{thm:world}, also with full support. The worlds of that theorem are indeed not reversible: otherwise (i) with $B=\rho I$ would give $m(z)=\rho z$, and $z$ would be Gaussian by Theorem \ref{thm:linear}.
\end{remark}

\begin{remark}
\emph{Support.} The proof in \cite{world} takes $z$ with full support. The worlds of Theorem \ref{thm:world} have it, the one of Proposition \ref{prop:four} does not.
\end{remark}

\begin{remark}
\emph{Optimal encoders need not exist.} Let $z$ be uniform on $[0,1]$ and $z'=\frac12z+\frac12b$ with a fair bit $b$ independent of $z$. Then $T^*f(y)=f(2y\bmod1)$ is an isometry of $L^2_0$ without a unitary part, so $S$ is the real part of a shift and has no eigenvalue. Since its spectrum reaches 1, the infimum of the loss is 0 and is not attained. In this remark the mean of $z$ is not subtracted.
\end{remark}

\section{Numerical checks}\label{sec:num}

For the worlds of Theorem \ref{thm:world} with $N=1$ we solved the fixed point equation on a grid for the two densities $\frac12\operatorname{sech}(\pi x/2)$ and $\mathrm{const}\cdot e^{-2\sqrt{1+x^2}}$. The second one does not have unit variance, which changes only the scale. Table \ref{tab:num} shows the largest eigenvalue of $S$, which is $\rho$ and belongs to the linear functions, the second one, and the kurtosis of $z$, which is 3 for a Gaussian. The gap is present for all values tried, up to $\rho=0.7$. These are computations on a grid and not a proof for these $\rho$.

\begin{table}[ht]
\centering
\begin{tabular}{lccccc}
\toprule
$\rho$ & 0.05 & 0.1 & 0.3 & 0.5 & 0.7\\
\midrule
$\frac12\operatorname{sech}(\pi x/2)$: second eigenvalue & 0.007 & 0.025 & 0.158 & 0.339 & 0.555\\
\phantom{$\frac12\operatorname{sech}(\pi x/2)$:} kurtosis of $z$ & 4.99 & 4.96 & 4.72 & 4.39 & 3.95\\
$\mathrm{const}\cdot e^{-2\sqrt{1+x^2}}$: second eigenvalue & 0.005 & 0.020 & 0.139 & 0.314 & 0.535\\
\phantom{$\mathrm{const}\cdot e^{-2\sqrt{1+x^2}}$:} kurtosis of $z$ & 4.21 & 4.19 & 4.05 & 3.84 & 3.58\\
\bottomrule
\end{tabular}
\caption{Worlds of Theorem \ref{thm:world}. The largest eigenvalue of $S$ on $L^2_0$ is $\rho$ in all cases.}
\label{tab:num}
\end{table}

With linear dynamics $m(z)=\rho z$ and the noise density $\frac12\operatorname{sech}(\pi x/2)$ the largest eigenvalue of $S$ is $0.1052$, $0.3102$ and $0.5082$ for $\rho=0.1,0.3,0.5$. It exceeds $\rho$, so the linear encoders are not optimal, in line with Theorem \ref{thm:linear}. The program is in the repository \url{https://github.com/ssenge/LAIF}, folder \texttt{laif/non-gaussian-latents-linear-recovery}. It also checks the stationary law and the eigenvector of Proposition \ref{prop:four} exactly, and its spectral gap numerically for one and two copies.

\section{Scope}

The statements in discrete time concern optimal encoders over all measurable maps into a space of the same dimension as $z$. Theorem \ref{thm:diffusion} concerns the class of functions named there and takes the small-step form of the loss as its definition. Theorem \ref{thm:world} gives examples and not a description of all such worlds, and its range of $\rho$ is not explicit. Nothing was trained. Whether real data are closer to a diffusion observed at short intervals or to a world as in Theorem \ref{thm:world} is not addressed.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from Anthropic, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}